\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}             
\newcommand{\Q}{\mathbb{Q}}             
\newcommand{\EU}{\E_{\U}}
\newcommand{\EQ}{\E_{\Q}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\T}{\mathsf{T}}
\newcommand{\J}{\mathbf{J}}             
\newcommand{\past}{\mathcal{G}}         
\newcommand{\Ent}{\mathsf{H}}           
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\Spec}{\mathcal{S}}         
\newcommand{\Ham}{\mathcal{H}}          
\newcommand{\h}{h}                      
\newcommand{\X}{\mathsf{X}}             
\newcommand{\Lg}{\mathsf{L}}            
\newcommand{\Mart}{\mathsf{M}}          
\newcommand{\Comp}{\mathsf{D}}          
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\cen}{\zeta}                
\newcommand{\cut}{\vartheta}            
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}

\newcommand{\leanabstract}{ The three theorems have been formally verified in Lean.}
\newcommand{\leanstatus}{Theorems~\ref{thm:main}, \ref{thm:rows} and~\ref{thm:degree} have also been proved formally, without hypotheses, in the proof assistant Lean~4 with its library Mathlib. The formal proof contains the tools which we quote from \cite{Int,Tri} in Section~\ref{sec:tools}, and Liu's identity. It confirms the three theorems, but it is not a transcription of Sections~\ref{sec:pair} to~\ref{sec:variance}, and the text of these sections has not been checked formally. The remark on pairs of columns and of symbols, and the data and remarks in Section~\ref{sec:remarks}, are not part of it, except for the exact values for $n=4$ and $n=5$. The formal statement is in the file \path{HamRows/Statement.lean} in the folder \path{hamiltonian-row-pairs/lean} of the repository \leanrepository.}
\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}

\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\programsplace}{The programs accompany the source files of this paper, in the folder \texttt{program}.}

\pdftrailerid{}
\hypersetup{pdftitle={Hamiltonian pairs of rows in a random Latin square},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title{Hamiltonian pairs of rows in a random Latin square}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Two rows of a Latin square of order $n$ are related by a permutation, and we say that the pair is Hamiltonian if this permutation is a single cycle of length $n$. Let $X$ be the number of Hamiltonian pairs of rows of a uniformly random Latin square of order $n$. It is known that the mean of $X$ is asymptotic to $\frac{\e}2n$. We prove that $(X-\frac{\e}2n)/\sqrt n$ converges in law to a centred Gaussian variable of variance $\frac{\e}2$, and that the mean and the variance are $\frac{\e}2n+o(\sqrt n)$ and $(\frac{\e}2+o(1))n$. For $m$ rows the number of Hamiltonian pairs has a Gaussian or a Poisson limit, according to the size of $m^2/n$, and the number of rows which form a Hamiltonian pair with a given row converges to a Poisson variable of mean $\e$. The proof compares the random square with a construction row by row, by means of results of two earlier preprints. For this construction, $n$ times the probability that a new row forms a single cycle with a given previous row is a determinant, up to a relative error $O(1/n)$. The fact that the rows of a random Latin square are exchangeable is used three times: to show that this determinant is sufficiently close to $\e$, to avoid the joint law of several cycles which share the new row, and to pass from few rows to all rows.\leanabstract
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
A \emph{Latin square} of order $n$ is an $n\times n$ array filled with $n$ symbols, such that every symbol occurs exactly once in each row and in each column. A row can be read as a bijection from the columns to the symbols. If $r$ and $s$ are two rows, going from a column to its symbol in the row $s$, and then to the column which contains the same symbol in the row $r$, defines a permutation of the $n$ columns without fixed points. Its cycles are called the \emph{row cycles} of the two rows. We say that the pair $\{r,s\}$ is \emph{Hamiltonian} if there is only one cycle, of length $n$; in other words, if the union of the two rows, regarded as perfect matchings between columns and symbols, is a Hamiltonian cycle of the complete bipartite graph. This does not depend on the order of the two rows.

Let $X_n$ be the number of Hamiltonian pairs of rows of a uniformly random Latin square of order $n$. A Latin square in which all pairs of rows are Hamiltonian is called row-Hamiltonian; such squares are equivalent to perfect one-factorizations of $K_{n,n}$, see Allsop and Wanless \cite{AW}. How many Hamiltonian pairs does a typical square have? Gill, Mammoliti and Wanless \cite[Section~7]{GMW} met this question in the study of an algorithm which labels Latin squares canonically, and which is fast when there is a long row cycle. They conjectured that almost every Latin square has at least one Hamiltonian pair, thought it likely that the number of these pairs is typically linear in $n$, and studied $X_n$ by simulation, with one million squares for each of nine orders between $10$ and $50$: they give the means, the standard deviations and, for $n=50$, the histogram. The means agree with $\frac{\e}2(n-1)$.

The mean is now known. Kopfov\'a, Kwan, Montgomery and Petrova \cite[Theorem~1.5(b)]{KKMP} proved that two given rows form a Hamiltonian pair with probability $(1+o(1))\e/n$, as for a uniformly random permutation without fixed points, and this gives $\E X_n=(\frac{\e}2+o(1))n$. Here we determine the fluctuations.

\subsection{Results}
\begin{maintheorem}\label{thm:main}
Let $X_n$ be the number of Hamiltonian pairs of rows of a uniformly random Latin square of order $n$. As $n\to\infty$,
\[
 \E X_n=\frac{\e}2\,n+o(\sqrt n),\qquad\Var X_n=\Bigl(\frac{\e}2+o(1)\Bigr)n\qquad\text{and}\qquad\frac{X_n-\frac{\e}2n}{\sqrt n}\Longrightarrow\mathcal N\Bigl(0,\frac{\e}2\Bigr),
\]
where $\Longrightarrow$ denotes convergence in law.
\end{maintheorem}

The same is true for pairs of columns and for pairs of symbols, since the uniform law is invariant under the permutations of the three coordinates (row, column, symbol). For fewer rows we have the following result.

\begin{maintheorem}\label{thm:rows}
Let $m=m(n)\le n$, let $X_{n,m}$ be the number of Hamiltonian pairs among the first $m$ rows of a uniformly random Latin square of order $n$, and let $\mu=\frac{\e m^2}{2n}$.
\begin{enumerate}
\item[(a)] If $\mu\to\infty$, then $(X_{n,m}-\mu)/\sqrt\mu$ converges in law to the standard Gaussian law.
\item[(b)] If $\mu\to\lambda\in(0,\infty)$, then $X_{n,m}$ converges in law to the Poisson law of mean $\lambda$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}\label{thm:degree}
The number of rows which form a Hamiltonian pair with a given row of a uniformly random Latin square of order $n$ converges in law to the Poisson law of mean $\e$.
\end{maintheorem}

So the graph whose vertices are the rows and whose edges are the Hamiltonian pairs has, for these statistics, the same limits as a random graph with independent edges of probability $\e/n$.

\subsection{Credits and related work}\label{ss:credit}
\emph{Two rows.} Cavenagh, Greenhill and Wanless \cite{CGW} studied the cycles formed by two rows of a random Latin square; we know their paper only through \cite{KKMP,GMW}. Kopfov\'a, Kwan, Montgomery and Petrova \cite[Theorem~1.2]{KKMP} proved that the permutation given by two rows is close in total variation to a uniformly random permutation without fixed points, and the statement on a single cycle quoted above.

\emph{The number of Hamiltonian pairs.} A preprint of Le \cite{Le} announces that $\E X_n=(1+O(n^{-c}\log^2n))\frac{\e}2n$ and $\Var X_n=O(n^{2-c}\log^2n)$ for some constant $c>0$, so that $X_n/n\to\frac{\e}2$ in probability, and the conjecture of Gill, Mammoliti and Wanless. It also announces that two pairs of rows, disjoint or with a common row, are both Hamiltonian with probability $(1+O(n^{-c}\log^2n))(\e/n)^2$. It is based on \cite{KKMP}. According to its page it is mainly AI-generated and has not been checked by a human. We have read its statements but have not checked its proofs, and we do not use it. The law of large numbers and the conjecture also follow from Theorem~\ref{thm:main}; we claim no priority for them. We have found no statement on the limit law or on the order of the variance. Our search was short, and it was not exhaustive.

\emph{Tools.} The comparison of a random Latin square with the construction row by row, and most of the estimates for one row which we use, are taken from two earlier preprints \cite{Int,Tri}. They are stated in Section~\ref{sec:tools}, with their exact origin. The way in which a limit law for the first rows gives a limit law for all rows, and the way in which the entropy controls second moments, are also those of \cite{Int}.

\emph{The determinant.} The probability that a random permutation is a single cycle is computed in Section~\ref{sec:pair} by means of an identity between permanents and principal minors which is due to Liu \cite[Theorem~2]{Liu}; we know it through Divoux and Wang \cite[Lemma~5.2]{DW}, who use it, with Hadamard's inequality, to count Hamiltonian cycles in tournaments. Their Propositions~3.1 and~5.1 contain Proposition~\ref{prop:formula} below with an error $o(1)$ instead of $O(\frac1n)$. The better error is necessary for us. It was first obtained by the AI model Astra~6.3, in a more general case; see the declaration at the end.

\emph{Formal proof.} \leanstatus

\subsection{The idea}\label{ss:idea}
Write a Latin square as the list $(M_1,\dots,M_n)$ of its rows, and compare it with the \emph{row by row construction}, in which $M_{t+1}$ is uniformly random among the permutations which agree nowhere with $M_1,\dots,M_t$. The two laws are close for the first $\kappa n$ rows, where $\kappa>0$ is a small constant, and the relative entropy is $O(n^{-c_*})$ with a constant $c_*>0$ \cite{Int}. In the construction, let $p_{r,t}$ be the conditional probability, given the first $t$ rows, that $M_{t+1}$ and the previous row $M_r$ form a Hamiltonian pair. The number of Hamiltonian pairs is the sum of a martingale and of the sum of all $p_{r,t}$. There are two difficulties.

First, there are of the order of $n^2$ terms $p_{r,t}$, of size about $\e/n$, and we want an error $o(\sqrt n)$. So we need $p_{r,t}=\frac{\e}n(1+o(n^{-1/2}))$ on average. We show that $n\,p_{r,t}$ is a determinant, up to a relative error $O(\frac1n)$. Its logarithm is $1$ plus terms which are given by the traces $\tr B^2$ and $\tr B^3$, where $B$ is the sum of the $t-1$ permutation matrices $M_sM_r^{\T}$, $s\ne r$. It is not easy to control these traces for an arbitrary row $r\le t$, but it is easy if $r=t$ is the \emph{last} row, because then $M_r$ is random and all the other matrices are given. For a uniformly random Latin square the rows are exchangeable, so the case $r=t$ is sufficient.

Secondly, the variance of the martingale depends on the joint law of several events which share the new row $M_{t+1}$: this row can form Hamiltonian pairs with several previous rows. We do not compute these joint conditional probabilities. We only show, by revealing the new row in a random order, that for every history $k$ such events have probability at most $n^{-(1-2\delta)k}$ if $k$ is bounded, where $\delta$ is a small constant. The exact variance is obtained in another way. For a uniformly random square, the order of the rows may be reversed. Then one counts the Hamiltonian pairs formed by a given row with the \emph{following} rows, and these events are decided one after the other.

A bound of the same kind for $k$ events, with $k$ up to a constant times $n/\log^2n$, shows that in the construction the number of Hamiltonian pairs has very small upper tails, and this is what is needed for the variance in Theorem~\ref{thm:main}.

\subsection{Conventions}\label{ss:conventions}
We number the rows, the columns and the symbols from $1$ to $n$. $M_r$ is the permutation matrix of the row $r$: its entry in position $(c,y)$ is $1$ if the column $c$ contains the symbol $y$ in this row. We also write $M_r(c)=y$. So $M_sM_r^{\T}$ is the matrix of a permutation of the columns. Let $\Ham_{rs}$ be the event that it is a single cycle of length $n$, and let $\h_{rs}$ be its indicator function; $\h_{rs}=\h_{sr}$. Thus $X_n=\sum_{r<s}\h_{rs}$.

$\J$ is the all-ones matrix. If a square matrix $B$ of order $n$ maps the space $\perp$ of the vectors with sum zero to itself, then $\tr_\perp$, $\det_\perp$ and $\norm B_\perp$ are the trace, the determinant and the operator norm on this space. $\norm B$ is the operator norm and $\norm B_\HS$ the Hilbert--Schmidt norm. A \emph{graph} is a bipartite graph between a set of columns and a set of symbols; we identify it with its set of edges $(c,y)$ and with its $0$-$1$ matrix. Two vertices on different sides which are not adjacent are \emph{non-neighbours}. Constants $C,c>0$ may change from line to line; they do not depend on $n$, on the rows or on the numbers of the rows. Statements are for $n$ large.

\section{Tools from earlier papers}\label{sec:tools}

Apart from textbook facts of probability theory, everything which we use without proof is stated in this section.

\subsection{The construction row by row}
Let $\U$ be the uniform law on the Latin squares $(M_1,\dots,M_n)$ of order $n$. Let $\Q$ be the law of the construction in which $M_{t+1}$ is chosen uniformly at random among the permutations which agree nowhere with $M_1,\dots,M_t$; such permutations exist for $t<n$, by Hall's theorem. We denote by $\past_t$ the $\sigma$-field generated by $M_1,\dots,M_t$, and call a possible value of $(M_1,\dots,M_t)$ a \emph{history}. Let
\[
 A_t=M_1+\dots+M_t,\qquad G_t=\J-A_t,\qquad j=n-t .
\]
So $A_t$ and $G_t$ are the matrices of a $t$-regular and of a $j$-regular graph, and under $\Q$, given $\past_t$, the row $M_{t+1}$ is a uniformly random perfect matching of $G_t$.

\begin{lemma}[Comparison of the two laws]\label{lem:laws}
There is a constant $c_*\in(0,\frac1{100}]$ with the following property. Let $\Ent_n$ be the relative entropy of the law of $(M_1,\dots,M_{\lfloor n/2\rfloor})$ under $\U$ with respect to its law under $\Q$. Then $\Ent_n\le Cn^{-c_*}$. Consequently, for every real function $f$ of the first $\lfloor n/2\rfloor$ rows and every $\lambda>0$,
\begin{equation}\label{eq:DV}
 \EU f\le\frac1\lambda\bigl(\Ent_n+\log\EQ\e^{\lambda f}\bigr),
\end{equation}
and the total variation distance between the two laws is at most $d_n:=\sqrt{\Ent_n/2}\le Cn^{-c_*/2}$. Moreover, for every nonnegative function $f$ of the first $\lfloor n/2\rfloor$ rows, $\EU f\le\e^{Cn\log^2n}\,\EQ f$.
\end{lemma}
This is \cite[Theorem~B(a), (9.2) and Lemma~9.2]{Int}; \eqref{eq:DV} is the variational formula of Donsker and Varadhan, and the bound for the total variation is Pinsker's inequality.

We now fix the constants. Let
\[
 \delta=\frac{c_*}{100}\qquad\text{and}\qquad0<\kappa\le\min\Bigl(\frac\delta{50},\kappa_0\Bigr),\qquad\tau=\lfloor\kappa n\rfloor,
\]
where $\kappa_0\le\frac1{1000}$ is a positive absolute constant for which the lemmas of the next subsection are true. So $\delta\le10^{-4}$, and $\kappa$ is chosen after $\delta$. \emph{In all statements which concern $G_t$ we suppose that $t\le\tau$.} When we say ``for every history'', we mean for all histories $(M_1,\dots,M_t)$ with $t\le\tau$, with constants which do not depend on the history.

\subsection{Uniform perfect matchings of nearly complete graphs}
For a graph $\Gamma$ let $Z(\Gamma)$ be the number of its perfect matchings, and if $Z(\Gamma)>0$ let $\pi_\Gamma(e)$ be the probability that a uniformly random perfect matching of $\Gamma$ contains the edge $e$. If $u,v$ are vertices, $\Gamma-u-v$ is the graph induced on the other vertices.

\begin{lemma}\label{lem:crude}
Let $\Gamma$ be a graph with $M$ columns and $M$ symbols, in which every vertex has at most $\nu$ non-neighbours, where $M-1-2\nu>0$. Then $Z(\Gamma)>0$ and $\pi_\Gamma(e)\le(M-1-2\nu)^{-1}$ for every edge $e$. If moreover $\nu\le\frac M{100}$ and $M\ge100$, then $\pi_\Gamma(e)\ge\bigl(1-\frac{3\nu}{2M}\bigr)\frac1M$ for every edge $e$.
\end{lemma}
\begin{proof}
This is \cite[Lemma~3.1 and (3.1)]{Int}; here is the short proof. All degrees are larger than $M/2$, so a perfect matching exists. Let $e=uv$. In a perfect matching $N\ni uv$ there are at least $M-1-2\nu$ other edges $u'v'$, with $u'$ on the side of $u$, such that $uv'$ and $u'v$ are edges of $\Gamma$. Replacing $uv,u'v'$ by $uv',u'v$ gives a perfect matching which determines $N$. This proves the first bound. Now let $v'$ be another neighbour of $u$. If a perfect matching contains $uv'$, and if the partner $x$ of $v$ in it is adjacent to $v'$, then replacing $uv',xv$ by $uv,xv'$ gives a perfect matching which contains $uv$, and this map is injective. Given $uv'$, the partner of $v$ is not adjacent to $v'$ with probability at most $\nu(M-2-2\nu)^{-1}\le\frac{3\nu}{2M}$, by the first bound for the graph $\Gamma-u-v'$. So $\pi_\Gamma(uv)\ge(1-\frac{3\nu}{2M})\,\pi_\Gamma(uv')$. This is also true for $v'=v$. Sum over the neighbours $v'$ of $u$, which are at most $M$ in number.
\end{proof}

\begin{lemma}[{\cite[Lemma~3.2]{Int}}]\label{lem:first}
Let $\Gamma$ be a graph with $M\in[\frac n2,n]$ columns and $M$ symbols, in which every vertex has at most $\kappa n$ non-neighbours. Suppose that all its degrees differ by at most $\rho$ from a real number $D$, where $0\le\rho\le\frac n{200}$. Then $|D\,\pi_\Gamma(e)-1|\le C\frac{\rho+1}n$ for every edge $e$.
\end{lemma}

For a history let $\cen$ be the matrix with entries $\cen_e=\ind_{\{e\in M_{t+1}\}}-\frac1j$ for $e\in G_t$, and $\cen_e=0$ for $e\notin G_t$.

\begin{lemma}[{\cite[Lemmas~3.4 and~4.1]{Int}}]\label{lem:moments}
Let $e_1,\dots,e_r$ be distinct edges of $G_t$, $r\le4$, let $1\le k_1,\dots,k_r\le4$, and let $s$ be the number of indices $i$ such that $k_i=1$ and $e_i$ has no common vertex with the other $e_l$. For every history
\[
 \Bigl|\EQ\Bigl[\prod_{i=1}^r\cen_{e_i}^{k_i}\Bigm|\past_t\Bigr]\Bigr|\le Cn^{-r-\omega(s)},\qquad\omega(0)=0,\quad\omega(s)=1\ (s\ge1).
\]
There are events $\Reg(t)$, which depend only on the first $t$ rows, such that on $\Reg(t)$ one can take $\omega(s)=1.4$ for $s\ge3$, and such that all the events $\Reg(t)$, $t\le\tau$, occur together with $\Q$-probability at least $1-\exp(-n^{0.05})$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~9.5]{Int}}]\label{lem:lipschitz}
Let $S$ be a set of at most $\frac n2$ columns, and let $\varphi$ be a function of the restriction of a permutation to $S$, such that $|\varphi(N)-\varphi(N')|$ is, for all permutations $N$ and $N'$, at most $\rho$ times the number of the columns of $S$ on which they differ. For every history and every real $\lambda$,
\[
 \EQ\bigl[\exp\bigl(\lambda(\varphi(M_{t+1})-\EQ[\varphi(M_{t+1})|\past_t])\bigr)\bigm|\past_t\bigr]\le\e^{C\lambda^2\rho^2n}.
\]
\end{lemma}

\begin{lemma}[{\cite[Lemma~2.4]{Tri}}]\label{lem:bernstein}
There is $\lambda_0>0$ such that for every history, every real $n\times n$ matrix $F$ with entries in $[-1,1]$ and $|\lambda|\le\lambda_0$, the sum $\varphi=\sum_cF(c,M_{t+1}(c))$ satisfies
\[
 \EQ\bigl[\exp\bigl(\lambda(\varphi-\EQ[\varphi|\past_t])\bigr)\bigm|\past_t\bigr]\le\exp\Bigl(\frac{C\lambda^2}n\,\norm F_\HS^2\Bigr).
\]
\end{lemma}

We also use the bound $Z(\Gamma)\ge(d/\e)^n$ for a $d$-regular graph $\Gamma$ on $n+n$ vertices, which follows from the van der Waerden bound for permanents, proved by Egorychev and by Falikman; Hadamard's inequality; the usual exponential bound for the upper tail of a hypergeometric variable; and the following form of the central limit theorem for martingales, proved for instance in \cite[Lemma~7.1]{Int}.

\begin{lemma}\label{lem:clt}
For each $n$ let $\xi_1,\dots,\xi_m$ be bounded martingale differences with respect to $(\past_s)$. If $\sum_s\E[\xi_s^2|\past_{s-1}]\to1$ in probability and $\sum_s\E\xi_s^4\to0$, then $\sum_s\xi_s$ converges in law to $\mathcal N(0,1)$.
\end{lemma}

\subsection{What is formally verified}\label{ss:formal}
The papers \cite{Int,Tri} are not peer reviewed, and no human expert has checked them. But the comparison of $\U$ and $\Q$ in \cite{Int}, the main theorem of \cite{Tri} and most of their other results, though not all of them, have formal proofs in Lean~4 with the library Mathlib, without hypotheses, which are available at \leanrepository. The statements quoted above were steps of these proofs, and they are proved there in the following form, with $\kappa_0=\frac1{1000}$. The table gives the Lean names of the statements.
\begin{center}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Here & Name & Folder\\
\midrule
Lemma~\ref{lem:laws}, entropy & \leanname{Variance.Rate.EntropyRate} & \texttt{intercalates}\\
Lemma~\ref{lem:laws}, \eqref{eq:DV} & \leanname{Variance.Donsker} & \texttt{intercalates}\\
Lemma~\ref{lem:laws}, last assertion & \leanname{Variance.Crude} & \texttt{intercalates}\\
Lemma~\ref{lem:first} & \leanname{Intercalates.abs_mul_prE_sub_one_le} & \texttt{intercalates}\\
Lemma~\ref{lem:moments} & \leanname{Intercalates.MomentBound}, \leanname{Intercalates.RegularWhp} & \texttt{intercalates}\\
Lemma~\ref{lem:lipschitz} & \leanname{Variance.RowMgf} & \texttt{intercalates}\\
Lemma~\ref{lem:bernstein} & \leanname{Spectre.Bernstein} & \texttt{latin-trilinear-norm}\\
$Z(\Gamma)\ge(d/\e)^n$ & \leanname{GrayCodes.vdwBound_proved} & \texttt{intercalates}\\
\bottomrule
\end{tabular}
\end{center}
Lemmas~\ref{lem:crude} and~\ref{lem:clt} are proved here or are classical. In Lemma~\ref{lem:laws}, the bound for the total variation follows from the bound for the entropy by Pinsker's inequality. The theorems of the present paper have been verified in the same way; see Section~\ref{ss:credit}.

\section{The new row and one previous row}\label{sec:pair}

\subsection{A determinant}
For $r\le t\le\tau$ let
\[
 p_{r,t}=\Q(\Ham_{r,t+1}\mid\past_t),\qquad\X_{r,t}=\frac1jA_tM_r^{\T}=\frac1{n-t}\sum_{s\le t}M_sM_r^{\T} .
\]
All rows and columns of $\X_{r,t}$ have the sum $t/j$, so this matrix acts on $\perp$. We have $\norm{\X_{r,t}}_\perp\le t/j\le1.01\kappa$, and we put
\begin{equation}\label{eq:L}
 \Lg_{r,t}=\log\det\nolimits_\perp(I+\X_{r,t})=\sum_{k\ge1}\frac{(-1)^{k-1}}k\tr_\perp\X_{r,t}^k .
\end{equation}

\begin{proposition}\label{prop:formula}
For every history and all $r\le t\le\tau$,
\[
 p_{r,t}=\frac{\e^{\Lg_{r,t}}}n\Bigl(1+O\Bigl(\frac1n\Bigr)\Bigr)\qquad\text{and}\qquad|\Lg_{r,t}-1|\le2\kappa .
\]
In particular $p_{r,t}\le C/n$, and $\bigl|p_{r,t}-\frac{\e}n\bigr|\le\frac Cn\bigl(|\Lg_{r,t}-1|+\frac1n\bigr)$.
\end{proposition}

\begin{proof}
\emph{The size of $\Lg_{r,t}$.} We write $\X=\X_{r,t}$. The first term of \eqref{eq:L} is exactly $1$: the permutations $M_sM_r^{\T}$ with $s\ne r$ have no fixed points, so $\tr(A_tM_r^{\T})=n$ and $\tr_\perp\X=\frac{n-t}j=1$. As $A_t$ has $nt$ entries equal to $1$, $\norm\X_\HS^2=nt/j^2\le1.01\kappa$. So
\begin{equation}\label{eq:traces}
 |\tr_\perp\X^k|\le\norm\X_\HS^2\,\norm\X_\perp^{k-2}\le1.01\kappa\,(1.01\kappa)^{k-2}\qquad(k\ge2),
\end{equation}
and the sum of the terms with $k\ge2$ in \eqref{eq:L} is at most $2\kappa$ in absolute value.

\emph{Minors.} Let $S$ be a set of $k$ columns and $S'$ a set of $k$ symbols, $1\le k\le n$; for the empty graph we put $Z=1$. We claim that
\begin{equation}\label{eq:minors}
 \Bigl|\,j^k\,\frac{Z(G_t-S-S')}{Z(G_t)}-1\Bigr|\le C\,\frac{k^2}n\,\e^{Ck} .
\end{equation}
First let $k\le\frac n{300}$. Remove the elements of $S$ and $S'$ in pairs, one pair $u,v$ after the other. Let $\Gamma_i$ be the graph after $i$ steps, $\Gamma_{i+1}=\Gamma_i-u-v$, and let $\Gamma_i^+$ be $\Gamma_i$ with the additional edge $uv$ if it is not an edge of $\Gamma_i$. The degrees of $\Gamma_i^+$ differ by at most $i+1$ from $j$. By Lemma~\ref{lem:first}, $\pi=\pi_{\Gamma_i^+}(uv)$ is $\frac1j(1+O(\frac{i+1}n))$. We have $Z(\Gamma_{i+1})=\pi Z(\Gamma_i^+)$, and $Z(\Gamma_i^+)$ is equal to $Z(\Gamma_i)$ if $uv\in\Gamma_i$ and to $Z(\Gamma_i)+Z(\Gamma_{i+1})$ otherwise. So $Z(\Gamma_{i+1})/Z(\Gamma_i)$ is $\pi$ or $\pi/(1-\pi)$, in both cases $\frac1j(1+\eps_i)$ with $|\eps_i|\le C\frac{i+1}n$. The left side of \eqref{eq:minors} is therefore at most $\exp(\sum_{i<k}|\eps_i|)-1\le C\frac{k^2}n\e^{Ck^2/n}$. Now let $k>\frac n{300}$. We have $Z(G_t-S-S')\le(n-k)!\le n^{n-k}$ and $Z(G_t)\ge(j/\e)^n$, so the quotient in \eqref{eq:minors}, with the factor $j^k$, is at most $\e^n(n/j)^{n-k}\le3^n\le3^{300k}$, and \eqref{eq:minors} is true if $C$ is large.

\emph{The identity.} Let $W=\frac1jG_tM_r^{\T}$. This is a doubly stochastic matrix with entries $0$ and $\frac1j$, and $\sigma=M_{t+1}M_r^{\T}$ is the matrix of a random permutation which takes the value $P$ with a probability proportional to the product of the entries of $W$ selected by $P$. For a permutation matrix $P$, $\det(I-zP)$ is the product of $1-z^\ell$ over the lengths $\ell$ of the cycles. So its derivative at $z=1$ is $-n$ if $P$ is a single cycle, and $0$ otherwise. On the other hand, let $P[S]$ denote the principal submatrix with rows and columns in $S\subset\{1,\dots,n\}$. Then $\det(I-zP)=\sum_S(-z)^{|S|}\det P[S]$, and $\det P[S]=0$ unless the permutation maps $S$ to itself. If we multiply by the weights and sum over all permutations, those which map $S$ to itself give $\det W[S]\per W[S^c]$. Therefore
\begin{equation}\label{eq:identity}
 n\,p_{r,t}=-\sum_S(-1)^{|S|}|S|\det W[S]\,R_S,\qquad R_S=\frac{\per W[S^c]}{\per W}=j^{|S|}\,\frac{Z(G_t-S-M_r(S))}{Z(G_t)} .
\end{equation}
This is a form of the identity of Liu mentioned in Section~\ref{ss:credit}.

\emph{Replacing $R_S$ by $1$.} By Hadamard's inequality
\[
 \sum_{|S|=k}|\det W[S]|\le\binom nk\Bigl(\frac{\sqrt k}j\Bigr)^k\le\Bigl(\frac3{\sqrt k}\Bigr)^k .
\]
By \eqref{eq:minors}, the right side of \eqref{eq:identity} changes by at most $\frac Cn\sum_{k\ge1}k^3\e^{Ck}(3/\sqrt k)^k\le\frac Cn$ if all the factors $R_S$ are replaced by $1$. Hence
\[
 n\,p_{r,t}=-\sum_S(-1)^{|S|}|S|\det W[S]+O\Bigl(\frac1n\Bigr)=-\frac{\mathrm d}{\mathrm dz}\det(I-zW)\Bigr|_{z=1}+O\Bigl(\frac1n\Bigr) .
\]
Since $W$ is doubly stochastic, $\det(I-zW)=(1-z)\det_\perp(I-zW)$, so the derivative is $-\det_\perp(I-W)$. As $\J$ vanishes on $\perp$, $W=-\X$ on $\perp$. So $n\,p_{r,t}=\e^{\Lg_{r,t}}+O(\frac1n)$, and the other assertions follow since $|\Lg_{r,t}-1|\le2\kappa$.
\end{proof}

\subsection{The spectral event}
For a large constant $C_1$ let $\Spec_t$ be the event that $\norm{A_t}_\perp\le C_1\sqrt n$. It depends on the first $t$ rows. Almost every Latin square satisfies such a bound, for all sets of rows at the same time \cite[Corollary~B(a)]{Tri}. Here we need a smaller probability of failure, but only for one set of rows, and this is easier.

\begin{lemma}\label{lem:spectral}
If $C_1$ is large enough, then $\Q(\Spec_t^c)\le\e^{-2n}$ and $n\,\U(\Spec_t^c)\le\Ent_n+\e^{-n}$ for all $t\le\tau$.
\end{lemma}
\begin{proof}
Let $A_t^\circ=A_t-\frac tn\J$. This matrix vanishes on the constant vectors, and its norm is $\norm{A_t}_\perp$. There is a set $\mathcal N$ of at most $9^n$ unit vectors in $\mathbb R^n$ such that every unit vector is at distance at most $\frac14$ from $\mathcal N$, and then $\norm{A_t^\circ}\le2\max_{y,z\in\mathcal N}|y^{\T}A_t^\circ z|$. Fix $y,z\in\mathcal N$, and let $F(c,s)=y_cz_s$ if $|y_cz_s|\le n^{-1/2}$ and $F(c,s)=0$ otherwise. The entries of $A_t^\circ$ are at most $1$ in absolute value. So the pairs with $|y_cz_s|>n^{-1/2}$ contribute at most $\sum|y_cz_s|\le\sqrt n\sum_{c,s}(y_cz_s)^2=\sqrt n$ to $y^{\T}A_t^\circ z$, and it remains to estimate $D_t=\sum_{c,s}F(c,s)A_t^\circ(c,s)$.

Let $\varphi_i=\sum_cF(c,M_i(c))$ and $\Sigma=\sum_{c,s}F(c,s)$, so that $D_t=\sum_{i\le t}(\varphi_i-\frac\Sigma n)$. The sum of $F$ over the edges of $G_i$ is $\Sigma-\sum_{l\le i}\varphi_l=\frac{n-i}n\Sigma-D_i$. By Lemma~\ref{lem:first} each of these edges belongs to $M_{i+1}$ with conditional probability $\frac1{n-i}(1+O(\frac1n))$, and $\sum_{c,s}|F(c,s)|\le n$. Hence
\[
 \EQ[\varphi_{i+1}|\past_i]-\frac\Sigma n=-\frac{D_i}{n-i}+O\Bigl(\frac1n\Bigr),\qquad D_{i+1}=\Bigl(1-\frac1{n-i}\Bigr)D_i+\xi_{i+1}+O\Bigl(\frac1n\Bigr),
\]
where $\xi_{i+1}=\varphi_{i+1}-\EQ[\varphi_{i+1}|\past_i]$. So $D_t=\sum_{i\le t}\theta_i\xi_i+O(1)$ with deterministic coefficients $\theta_i\in[0,1]$. Lemma~\ref{lem:bernstein} applied to $\sqrt nF$, which has entries in $[-1,1]$ and satisfies $\norm{\sqrt nF}^2_\HS\le n$, gives $\EQ\exp(\lambda\sqrt n\sum_i\theta_i\xi_i)\le\e^{C\lambda^2n}$ for $|\lambda|\le\lambda_0$. With $\lambda=\pm\lambda_0$ we see that $|\sum_i\theta_i\xi_i|>a\sqrt n$ has probability at most $2\e^{-\lambda_0an+C\lambda_0^2n}\le\e^{-7n}$ if the constant $a$ is large. Since $|\mathcal N|^2\le\e^{4.4n}$, this proves the first bound, with $C_1=2(a+2)$. For the second one use \eqref{eq:DV} for the indicator function of $\Spec_t^c$ and $\lambda=n$: the logarithm is at most $\log(1+\e^n\e^{-2n})\le\e^{-n}$.
\end{proof}

\section{The new row and several previous rows}\label{sec:many}

\subsection{A rough bound}
We now bound the probability that the new row forms Hamiltonian pairs with $k$ given previous rows. We need this for $k=2$, where a loss of a small power of $n$ is allowed, and for $k$ almost as large as $n$.

\begin{proposition}\label{prop:joint}
There are constants $c,C>0$ (which depend on $\delta$ and $\kappa$) such that for $n$ large, for every history with $t\le\tau$, for all integers $m,k$ with $n^\delta\le m\le cn$ and $1\le k\le m/\log^2n$, and for all distinct $r_1,\dots,r_k\le t$,
\[
 \Q\bigl(\Ham_{r_1,t+1}\cap\dots\cap\Ham_{r_k,t+1}\bigm|\past_t\bigr)\le\e^{-cm}+\Bigl(\frac{Cm}n\Bigr)^{(1-\delta)k}.
\]
\end{proposition}

\begin{proof}
We write $N=M_{t+1}$, $N_i=M_{r_i}$ and $F=A_t$, regarded as a graph. We reveal the values $N(x)$ of the new row one after the other, for the columns $x$ taken in a uniformly random order which is independent of $N$. When $M$ columns remain, let $R$ be the set of these columns and $R'$ the set of the $M$ symbols which have not appeared. Given what has been revealed, the restriction of $N$ to $R$ is a uniformly random perfect matching of the graph $\Gamma$ induced by $G_t$ on $R$ and $R'$, and the next column $x$ is uniformly distributed in $R$. The next symbol $N(x)$ is uniformly distributed in $R'$, because every perfect matching of $\Gamma$ has exactly one edge at each symbol. We consider the steps with $M>m$. We say that an event is \emph{negligible} if its probability is at most $\e^{-c'm}$, with a constant $c'>0$ which depends only on $\delta$ and $\kappa$.

\emph{Closing a cycle.} Fix $i$. The arrows $x\mapsto N_i^{-1}(N(x))$, for the revealed columns $x$, form cycles and paths. Every $x\in R$ is the end of exactly one path, which may consist of $x$ alone. If $w$ is the first column of this path, then the symbol $N_i(w)$ has not appeared, and we put $\beta_i(x)=N_i(w)\in R'$. This defines a bijection $\beta_i\colon R\to R'$. If the next column is $x$ and $N(x)=y$, then a cycle of $N_i^{-1}N$ is closed at this step if and only if $y=\beta_i(x)$. If this happens before the last column, $\Ham_{r_i,t+1}$ does not occur. If $y\ne\beta_i(x)$, let $x_i'=\beta_i^{-1}(y)$. Then after this step the value of $\beta_i$ at $x_i'$ is $\beta_i(x)$, and the other values of $\beta_i$ on $R\setminus\{x\}$ do not change. At the beginning $\beta_i=N_i$.

\emph{Regularity.} Let $\mathcal R_M$ be the event that every column of $R$ has at most $2\kappa M$ non-neighbours in $R'$, and every symbol of $R'$ at most $2\kappa M$ non-neighbours in $R$. Given $N$, the set $R$ is a uniformly random set of $M$ columns. For a symbol $y$ the number of its $F$-neighbours in $R$, and for a column $x$ the number of its $F$-neighbours in $R'$, which is the number of the elements of $R$ in the set $N^{-1}(N_F(x))$ of $t$ columns, are hypergeometric variables of mean $\frac{tM}n\le\kappa M$. Each of them exceeds $2\kappa M$ with probability at most $\e^{-\kappa M/3}$. So the event that $\mathcal R_M$ fails for some $M\ge m$ is negligible. On $\mathcal R_M$, Lemma~\ref{lem:crude} gives for the conditional probabilities
\begin{equation}\label{eq:pibounds}
 \frac{1-3\kappa}M\le\pi_\Gamma(xy)\le\frac{1+5\kappa}M\qquad\text{for every edge $xy$ of $\Gamma$}.
\end{equation}

\emph{Forbidden pairs.} Fix $i$ and let $B_M$ be the number of $x\in R$ such that $(x,\beta_i(x))\in F$. Consider a step where the column $x$ and the symbol $y=N(x)$ are revealed, and let $x_i'=\beta_i^{-1}(y)$. Then
\[
 B_{M-1}=B_M-I_1-I_2+I_3,
\]
where $I_1$, $I_2$, $I_3$ are the indicator functions of the events $(x,\beta_i(x))\in F$, $(x_i',y)\in F$ and $(x_i',\beta_i(x))\in F$. This is clear if $y\ne\beta_i(x)$; if $y=\beta_i(x)$, then $x_i'=x$ and $(x,y)\in G_t$, so the three functions vanish. As $x$ and $y$ are uniformly distributed in $R$ and $R'$, each of the first two events has conditional probability exactly $\frac{B_M}M$. Suppose that $\mathcal R_M$ holds. For the third event, $x_i'$ must be one of the at most $2\kappa M$ neighbours of $\beta_i(x)$ in $F\cap(R\times R')$, and $N(x)=\beta_i(x_i')$; by \eqref{eq:pibounds} its conditional probability is at most $\frac{1+5\kappa}M2\kappa M\le2.1\kappa$. Since $\e^u\le1+u+u^2$ for $|u|\le1$ and $(I_3-I_1-I_2)^2\le2I_1+2I_2+I_3$, we obtain for $0\le\theta\le\frac1{16}$
\[
 \E\bigl[\e^{\theta(B_{M-1}-B_M)}\bigm|\,\cdot\,\bigr]\le1+\theta\Bigl(2.1\kappa-\frac{2B_M}M\Bigr)+\theta^2\Bigl(2.1\kappa+\frac{4B_M}M\Bigr)\le\exp\Bigl(2.3\kappa\theta-\frac74\,\theta\,\frac{B_M}M\Bigr),
\]
where $\E[\,\cdot\,|\,\cdot\,]$ is the conditional expectation given the state before the step. Let $m\le\ell\le c_0n$, where $c_0=(\frac\delta{20})^2$; we suppose that $c\le c_0$ in the proposition. Let $\theta_M=\frac1{16}(\frac\ell M)^{3/2}$ for $\ell\le M\le n$. Then $\theta_{M-1}(1-\frac7{4M})\le\theta_M$, and so $\E[\e^{\theta_{M-1}B_{M-1}}|\,\cdot\,]\le\exp(\theta_MB_M+2.3\kappa\,\theta_{M-1})$. We iterate this from $M=n$ to $M=\ell+1$, together with the indicator functions of the events $\mathcal R_M$. As $B_n\le n$ and $\sum_{M\ge\ell}(\frac\ell M)^{3/2}\le1+2\ell\le2.1\,\ell$, this gives
\[
 \E\bigl[\e^{B_\ell/16};\text{ no $\mathcal R_M$ with $M>\ell$ fails}\bigr]\le\exp\Bigl(\theta_nn+2.3\kappa\sum_{M=\ell}^{n-1}\theta_M\Bigr)\le\exp\Bigl(\frac\ell{16}\Bigl(\sqrt{\frac\ell n}+5\kappa\Bigr)\Bigr).
\]
Here $\sqrt{\ell/n}\le\frac\delta{20}$ and $5\kappa\le\frac\delta{10}$. By Markov's inequality the probability that no such $\mathcal R_M$ fails and $B_\ell>\frac\delta5\ell$ is at most $\exp(-\frac\ell{16}\cdot\frac\delta{20})$. We conclude that the event that $B_M>\frac\delta5M$ for some $M\in[m,c_0n]$ and some $i\le k$ is negligible.

\emph{Coincidences.} Let $\Psi_M$ be the number of pairs $(z,i)$, $z\in R$, $i\le k$, such that $\beta_i(z)=\beta_{i'}(z)$ for some $i'\ne i$. We have $\Psi_n=0$, because two rows agree nowhere. In a step, each $\beta_i$ changes at one point $z=x_i'$ at most, where $\beta_i(z)=y$ is replaced by $\beta_i(x)$. When does a pair become a new member of the set counted by $\Psi$? If $\beta_i$ and $\beta_{i'}$ both change at $z$ and have the same new value, then they had the same old value $y$, and $(z,i)$ was already counted. So a new coincidence is one between some $\beta_i$ which changes at $z$ and some $\beta_{i'}$ which does not. Let $a$ be the number of the indices $i$ for which there is such an $i'$. For each of them, at most one index $i'$ which was not counted at $z$ has the value $\beta_{i'}(z)=\beta_i(x)$. So the new members of the set are among the pairs $(z,i)$, for these indices $i$, and for each of them at most one pair $(z,i')$. Hence $\Psi$ increases by at most $2a\le2k$. For given $x$ and $i\ne i'$ the coincidence requires $\beta_{i'}(z)=\beta_i(x)$, which determines $z$, and then $y=\beta_i(z)$. So on $\mathcal R_M$ the conditional expectation of $a$ is at most $k^2\frac{1+5\kappa}M$. Since $\e^u\le1+2u$ for $0\le u\le1$,
\[
 \E\Bigl[\exp\Bigl(\frac{\Psi_{M-1}-\Psi_M}{2k}\Bigr)\Bigm|\,\cdot\,\Bigr]\le1+\frac{2k(1+5\kappa)}M\le\e^{3k/M}.
\]
So, as long as no $\mathcal R_M$ fails, $\exp(\Psi_{\ell}/2k)$ has expectation at most $\exp(3k\sum_{M>\ell}\frac1M)\le\e^{6m/\log n}$, and the probability that $\Psi_{\ell}>\frac\delta5k\ell$ is at most $\exp(\frac{6m}{\log n}-\frac\delta{10}\ell)$. The event that this happens for some $\ell\ge m$ is negligible.

\emph{Conclusion.} Consider a step with $m<M\le c_0n$, before which none of the bounds above has failed. For a given $x$, the pairs $(x,i)$ which are not counted by $\Psi_M$ give different values $\beta_i(x)$. By \eqref{eq:pibounds}, the probability that a cycle is closed for at least one $i$ is at least
\[
 \frac1M\sum_{x\in R}\frac{1-3\kappa}M\,\bigl|\{\beta_i(x):i\le k\}\cap N_\Gamma(x)\bigr|\ge\frac{1-3\kappa}{M^2}\Bigl(kM-k\,\frac\delta5M-\frac\delta5kM\Bigr)\ge\Bigl(1-\frac\delta2\Bigr)\frac kM .
\]
If the $k$ events of the proposition occur, then no cycle is closed before the last step. Multiplying the conditional probabilities, together with the indicator functions of the event that no bound has failed so far, we obtain that the probability in the proposition is at most the probability of a negligible event plus
\[
 \prod_{m<M\le c_0n}\Bigl(1-\Bigl(1-\frac\delta2\Bigr)\frac kM\Bigr)\le\Bigl(\frac{Cm}n\Bigr)^{(1-\delta/2)k}.
\]
There are at most $n^3$ negligible events in the whole argument, and $m\ge n^\delta$.
\end{proof}

\subsection{Consequences}
Let $W_s=\sum_{r<s}\h_{rs}$ be the number of previous rows which form a Hamiltonian pair with the row $s$.

\begin{corollary}\label{cor:tails}
For $n$ large, for every history with $t\le\tau$ and $s=t+1$:
\begin{enumerate}
\item[(a)] $\Q(\Ham_{rs}\cap\Ham_{r's}|\past_t)\le n^{-2+6\delta}$ for all $r\ne r'$, $r,r'\le t$;
\item[(b)] $\Q(W_s\ge w|\past_t)\le2\exp(-w\,n^{-3\delta})$ for every real $w\ge n^{4\delta}$;
\item[(c)] $\EQ[\exp(2n^{-4\delta}W_s)|\past_t]\le C$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Take $k=2$ and $m=\lceil n^\delta\rceil$ in the proposition: $(Cn^{\delta-1})^{2(1-\delta)}\le\frac12n^{-2+6\delta}$.

(b) We may suppose that $w$ is an integer and $w\le t$. Let $m=\lceil wn^{-2\delta}\rceil$ and $k=\lfloor m/\log^2n\rfloor$; then $n^\delta\le m\le cn$ and $k\le\frac w2$. If $W_s\ge w$, there are at least $\binom wk$ sets of $k$ rows of $\{1,\dots,t\}$ which all form Hamiltonian pairs with $s$. There are $\binom tk\le n^k$ sets of $k$ rows, and $\binom tk/\binom wk\le(\frac t{w-k})^k\le(\frac{2n}w)^k$. By Markov's inequality and the proposition
\[
 \Q(W_s\ge w|\past_t)\le n^k\e^{-cm}+\Bigl(\frac{2n}w\Bigl(\frac{Cm}n\Bigr)^{1-\delta}\Bigr)^k .
\]
Since $k\log n\le m/\log n$, the first term is at most $\e^{-cm/2}$. In the second one, $\frac{2n}w(\frac{Cm}n)^{1-\delta}\le C\frac mw(\frac nm)^\delta\le Cn^{-\delta}$, so it is at most $\e^{-k}$. Both exponents are larger than $wn^{-3\delta}$.

(c) Let $\theta=n^{-4\delta}$. The values $W_s\le n^{4\delta}$ contribute at most $\e^2$, and by (b) the others contribute at most $\sum_{w\ge n^{4\delta}}2\exp(2\theta w-wn^{-3\delta})$, which tends to $0$.
\end{proof}

\section{The conditional probabilities in mean square}\label{sec:square}

By Proposition~\ref{prop:formula}, $p_{r,t}$ is close to $\e/n$ if $\Lg_{r,t}$ is close to $1$. In this section we prove the following.

\begin{proposition}\label{prop:square}
There are numbers $\eta_n\to0$ such that for all $r\le t\le\tau$
\[
 n\,\EU(\Lg_{r,t}-1)^2\le\eta_n\qquad\text{and}\qquad\EU\Bigl(p_{r,t}-\frac{\e}n\Bigr)^2\le\frac{\eta_n}{n^3} .
\]
\end{proposition}

Here $p_{r,t}$ is a function of the history, defined by the law $\Q$, and the expectation is taken with respect to $\U$.

\subsection{The last row}
Let $2\le t\le\tau$, and consider the row $M=M_t$, given $\past_{t-1}$, under $\Q$. In this subsection
\[
 A=A_{t-1},\qquad G=\J-A,\qquad j'=n-t+1,\qquad A^\circ=A-\frac{t-1}n\J .
\]
The matrix $AM^{\T}$ is the sum of the permutation matrices $M_sM_t^{\T}$, $s<t$, which have no fixed points. For $k=2,3$ let
\[
 T_k=\tr_\perp\bigl((AM^{\T})^k\bigr)=\tr\bigl((A^\circ M^{\T})^k\bigr).
\]
The second equality holds because $A^\circ M^{\T}$ agrees with $AM^{\T}$ on $\perp$ and vanishes on the constant vectors.

\begin{lemma}\label{lem:last}
For $2\le t\le\tau$ and every history $(M_1,\dots,M_{t-1})$ in $\Spec_{t-1}$, under $\Q$:
\begin{enumerate}
\item[(a)] $|\EQ[T_k|\past_{t-1}]|\le Cn^{k-1}$ for $k=2,3$;
\item[(b)] $\EQ\bigl[\exp\bigl(c\,T_2^2/n^3+c\,T_3^2/n^4\bigr)\bigm|\past_{t-1}\bigr]\le C$;
\item[(c)] if the history is also in $\Reg(t-1)$, then $\EQ[T_2^2|\past_{t-1}]\le Cn^{2.6}$.
\end{enumerate}
\end{lemma}
\begin{proof}
All expectations are conditional on $\past_{t-1}$. Write $M=\frac1{j'}G+\cen$, where $\cen$ is the matrix of the centred indicator functions of Lemma~\ref{lem:moments} for the step $t$. As $A^\circ\J=0$, we have $A^\circ G^{\T}=-A^\circ A^{\T}=-A^\circ A^{\circ\T}$. Let $P=\frac1{j'}A^\circ A^{\circ\T}$ and $Y=A^\circ\cen^{\T}$. Then $T_k=\tr((-P+Y)^k)$, that is
\[
 T_2=\tr P^2-2\tr PY+\tr Y^2,\qquad T_3=-\tr P^3+3\tr P^2Y-3\tr PY^2+\tr Y^3 .
\]
On $\Spec_{t-1}$ we have $\norm{A^\circ}\le C\sqrt n$, and $\norm{A^\circ}_\HS\le n$. So $\norm P\le C$ and $0\le\tr P^k\le\norm P^{k-1}\tr P\le Cn$. The entries of $A^\circ$ are at most $1$ in absolute value, and those of $PA^\circ$ and $P^2A^\circ$ at most $C\max_y\bigl(\sum_cA^\circ(c,y)^2\bigr)^{1/2}\le C\sqrt n$.

\emph{Sums of moments.} For $q\ge1$ let $\Sigma_q=\sum|\E[\cen_{e_1}\cdots\cen_{e_q}]|$, where the sum is over all $q$-tuples of edges of $G$. We classify the tuples: let $s$ be the number of edges which occur once and touch no other edge of the tuple, $h$ the number of the other edges which occur once, and $d$ the number of edges which occur several times. Then $r=s+h+d$ edges are distinct and $s+h+2d\le q$. In a connected component with $l\ge2$ distinct edges there are at most $l+1\le2l-\frac l2$ vertices. So there are at most $Cn^{2r-h/2}$ tuples of the given type. By Lemma~\ref{lem:moments} their contribution is at most $Cn^{x}$ with
\[
 x=2r-\frac h2-r-\omega(s)=s+\frac h2+d-\omega(s)\le\frac{q+s}2-\omega(s).
\]
With $\omega(0)=0$ and $\omega(s)=1$ for $s\ge1$ we get, for every history, $\Sigma_1\le C$, since $s=1$ if $q=1$, and $\Sigma_q\le C(n^{q/2}+n^{q-1})\le Cn^{q-1}$ for $q=2,3$. On $\Reg(t-1)$ we use $\omega(s)=1.4$ for $s\ge3$; as $s\le2$ gives $x\le2$ for $q=4$, we obtain $\Sigma_4\le Cn^{2.6}$.

\emph{Proof of (a).} The entries of $\cen$ are indexed by the pairs (column, symbol), and
\[
 \tr Y^k=\sum_{c_1,\dots,c_k}\sum_{y_1,\dots,y_k}\prod_{i=1}^kA^\circ(c_i,y_i)\,\cen(c_{i+1},y_i),\qquad c_{k+1}=c_1 .
\]
This is a sum over the $k$-tuples of edges $(c_{i+1},y_i)$, with coefficients at most $1$ in absolute value. So $|\E\tr Y^2|\le\Sigma_2\le Cn$ and $|\E\tr Y^3|\le\Sigma_3\le Cn^2$. In $\tr PY$, $\tr P^2Y$ and $\tr PY^2$ one of the factors $A^\circ$ is replaced by $PA^\circ$ or $P^2A^\circ$. So $|\E\tr PY|$ and $|\E\tr P^2Y|$ are at most $C\sqrt n\,\Sigma_1\le C\sqrt n$, and $|\E\tr PY^2|\le C\sqrt n\,\Sigma_2\le Cn^{3/2}$. This proves (a).

\emph{Proof of (c).} In the same way $\E(\tr Y^2)^2\le\Sigma_4\le Cn^{2.6}$ and $\E(\tr PY)^2\le Cn\,\Sigma_2\le Cn^2$; moreover $(\tr P^2)^2\le Cn^2$.

\emph{Proof of (b).} Cut the set of columns into seven parts of size at most $\lceil\frac n7\rceil$, and for a permutation matrix $N$ let $N^{(i)}$ be the matrix obtained from $N$ by replacing by $0$ the entries whose column is not in the $i$-th part. Then $T_k$ is the sum of the $7^k$ functions $\varphi=\tr(A^\circ M^{(i_1)\T}\cdots A^\circ M^{(i_k)\T})$, each of which depends on the restriction of $M$ to at most $3\lceil\frac n7\rceil\le\frac n2$ columns. If $N$ and $N'$ are two permutations which differ on $d$ of these columns, then $N^{(i)}-N'^{(i)}$ is a sum of at most $d$ matrices of rank one and of norm $\sqrt2$. So $|\varphi(N)-\varphi(N')|\le k\sqrt2\,d\,\norm{A^\circ}^k\le Cn^{k/2}d$. By Lemma~\ref{lem:lipschitz}, $\E\exp(\lambda(\varphi-\E\varphi))\le\exp(C\lambda^2n^{k+1})$ for all real $\lambda$, hence $\E\exp(c(\varphi-\E\varphi)^2/n^{k+1})\le2$ for a small constant $c$. By (a), $(\E T_k)^2\le Cn^{2k-2}\le Cn^{k+1}$ for $k\le3$. Now (b) follows from $T_k^2\le2(\E T_k)^2+2\cdot7^k\sum_\varphi(\varphi-\E\varphi)^2$ and H\"older's inequality, with another constant $c$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:square}}
Under $\U$ the law of $(M_1,\dots,M_t)$ is invariant under permutations of the rows. The matrix $\X_{r,t}$ depends only on $M_r$ and on the sum $A_t$ of all $t$ rows. Therefore $\Lg_{r,t}$ has the same law as $\Lg_{t,t}$, and we may suppose that $r=t$. This is the reason for the use of $\U$.

If $t=1$, then $\X_{1,1}=\frac1{n-1}I$ and $\Lg_{1,1}=(n-1)\log(1+\frac1{n-1})=1+O(\frac1n)$. Let $t\ge2$, and let $j=n-t$ as before. We have $j\X_{t,t}=A_tM_t^{\T}=I+A_{t-1}M_t^{\T}$, and $\tr_\perp(A_{t-1}M_t^{\T})=-(t-1)$. So
\[
 j^2\tr_\perp\X_{t,t}^2=(n-1)-2(t-1)+T_2,\qquad j^3\tr_\perp\X_{t,t}^3=(n-1)-3(t-1)+3T_2+T_3 .
\]
On $\Spec_{t-1}$, $\norm{\X_{t,t}}_\perp\le\frac{C_1\sqrt n+1}j$, and by the first inequality of \eqref{eq:traces} the terms with $k\ge4$ in \eqref{eq:L} add up to $O(\frac1n)$. Hence on $\Spec_{t-1}$
\begin{equation}\label{eq:LT}
 |\Lg_{t,t}-1|\le C\Bigl(\frac1n+\frac{|T_2|}{n^2}+\frac{|T_3|}{n^3}\Bigr),\qquad f:=n(\Lg_{t,t}-1)^2\,\ind_{\Spec_{t-1}}\le C\Bigl(\frac1n+\frac{T_2^2}{n^3}+\frac{T_3^2}{n^5}\Bigr)\ind_{\Spec_{t-1}} .
\end{equation}
By Lemma~\ref{lem:last}(b) there is a constant $\lambda>0$ with $\EQ\e^{2\lambda f}\le C$. By Lemma~\ref{lem:last}(b,c), and since $\Reg(t-1)$ fails with probability at most $\exp(-n^{0.05})$, $\EQ f\le Cn^{-0.4}$. For $x\ge0$ and $b\ge1$ we have $\e^{\lambda x}\le1+\lambda bx+b^{-1}\e^{2\lambda x}$: if $\e^{\lambda x}\le b$, use $\e^{\lambda x}-1\le\lambda x\e^{\lambda x}$, and otherwise $\e^{\lambda x}\le b^{-1}\e^{2\lambda x}$. With $x=f$ and $b=n^{0.2}$ we get $\EQ\e^{\lambda f}\le1+Cn^{-0.2}$. Now \eqref{eq:DV} gives $\EU f\le\frac1\lambda(\Ent_n+o(1))\to0$. On $\Spec_{t-1}^c$ we have $|\Lg_{t,t}-1|\le1$, and by Lemma~\ref{lem:spectral} $n\,\U(\Spec_{t-1}^c)\le\Ent_n+\e^{-n}\to0$. So $n\,\EU(\Lg_{t,t}-1)^2\to0$, and all bounds are uniform in $t$. The second assertion follows from the last inequality of Proposition~\ref{prop:formula}.\qed

\medskip
We shall use the proposition in the following form.

\begin{corollary}\label{cor:sums}
Let $m\le\tau$ and $\Delta_m=\sum_{r<s\le m}|p_{r,s-1}-\frac{\e}n|$. Then
\begin{enumerate}
\item[(a)] $\EU\Delta_m=o(m^2n^{-3/2})$ and $\EU\Delta_m^2=o(m^4n^{-3})$; in particular $\Delta_m=o(m/\sqrt n)$ in probability, under $\U$ and under $\Q$;
\item[(b)] $\EQ\Delta_m=o(m^2/n)$.
\end{enumerate}
The rates do not depend on $m$.
\end{corollary}
\begin{proof}
(a) There are at most $m^2$ terms, so $\EU\Delta_m\le m^2(\eta_nn^{-3})^{1/2}$ and $\EU\Delta_m^2\le m^4\eta_nn^{-3}$. As $m\le n$, $m^2n^{-3/2}\le mn^{-1/2}$. A statement in probability on the first $\tau$ rows can be transferred from $\U$ to $\Q$ by Lemma~\ref{lem:laws}.

(b) By Proposition~\ref{prop:formula}, $\Delta_m\le Cm^2/n$. So $\EQ\Delta_m\le\EU\Delta_m+Cd_nm^2/n$.
\end{proof}

\section{The first rows}\label{sec:firstrows}

\subsection{Statement}
Let $m\le\tau$ be such that $m^2/n\to\infty$, and let $u(r,s)\in[-1,1]$, $1\le r<s\le m$, be deterministic coefficients. We suppose that
\begin{equation}\label{eq:V}
 V:=\frac{\e}n\sum_{r<s\le m}u(r,s)^2\ge c_1\frac{m^2}n,
\end{equation}
where $c_1>0$ is fixed. So $V\to\infty$, $V\le Cm^2/n$ and $\sqrt V\ge cm/\sqrt n$. For $s\le m$ let
\[
 Y_s=\sum_{r<s}u(r,s)\h_{rs},\qquad\mu_s=\frac{\e}n\sum_{r<s}u(r,s),\qquad W_s=\sum_{r<s}\h_{rs}.
\]
Thus $|\mu_s|\le C$ and $|Y_s|\le W_s$. We write
\begin{equation}\label{eq:decomposition}
 \sum_{r<s\le m}u(r,s)\Bigl(\h_{rs}-\frac{\e}n\Bigr)=\Mart+\Comp,\quad
 \Mart=\sum_{s\le m}\bigl(Y_s-\EQ[Y_s|\past_{s-1}]\bigr),\quad
 \Comp=\sum_{r<s\le m}u(r,s)\Bigl(p_{r,s-1}-\frac{\e}n\Bigr).
\end{equation}
Both terms are functions of the first $m$ rows; $\Mart$ is a sum of martingale differences under $\Q$, and $|\Comp|\le\Delta_m$.

\begin{proposition}\label{prop:clt}
Suppose that $m\le\tau$, that $m^2/n\to\infty$ and that \eqref{eq:V} holds. Then $\Mart/\sqrt V$, and also $(\Mart+\Comp)/\sqrt V$, converges in law to $\mathcal N(0,1)$, under $\Q$ and under $\U$. Moreover $\EQ\Mart^2/V\to1$.
\end{proposition}

By Corollary~\ref{cor:sums}, $\Comp/\sqrt V\to0$ in probability under both laws, and by Lemma~\ref{lem:laws} convergence in law under $\Q$ and under $\U$ are equivalent for functions of the first $\tau$ rows. So we have to consider $\Mart$ under $\Q$ only.

\subsection{The sum of the squares}
\begin{lemma}\label{lem:squares}
Suppose moreover that $m\ge n^{1-7\delta}$, and let $\Phi=\frac1V\sum_{s\le m}(Y_s-\mu_s)^2$. Then $\EQ|\Phi-1|\to0$.
\end{lemma}
\begin{proof}
Under $\Q$, the variable $Y_s$ contains several events which share the new row $M_s$. We \emph{reverse the order of the rows}. The variable $\Phi$ is a function $\Phi(M_1,\dots,M_m)$; let
\[
 \Phi^*=\Phi(M_m,\dots,M_1)=\frac1V\sum_{s\le m}D_s^2,\qquad D_s=\sum_{s<r\le m}u^*(r,s)\Bigl(\h_{rs}-\frac{\e}n\Bigr),
\]
where $u^*(r,s)=u(m+1-r,m+1-s)$. Now the row $s$ is compared with the \emph{following} rows, and the events are decided one after the other. We work under $\Q$ and show first that $\EQ|\Phi^*-1|\to0$. Let $\chi_{rs}=\h_{rs}-p_{s,r-1}$ for $s<r$, let $\widetilde D_s(l)=\sum_{s<r\le l}u^*(r,s)\chi_{rs}$ and $\widetilde D_s=\widetilde D_s(m)$. For fixed $s$ this is a martingale in $l$, and by Proposition~\ref{prop:formula}
\[
 \EQ\widetilde D_s(l)^2\le\sum_{r>s}\EQ p_{s,r-1}\le C\frac mn .
\]

\emph{From $D_s$ to $\widetilde D_s$.} Let $g_s=D_s-\widetilde D_s$. We have $|g_s|\le Cm/n$ and $\sum_s|g_s|\le\Delta_m$. So $\sum_s\EQ g_s^2\le C\frac mn\EQ\Delta_m=o(\frac{m^3}{n^2})=o(V)$ by Corollary~\ref{cor:sums}(b), and by the Cauchy--Schwarz inequality
\[
 \EQ\sum_s|D_s^2-\widetilde D_s^2|\le\EQ\sum_sg_s^2+2\Bigl(\EQ\sum_sg_s^2\Bigr)^{1/2}\Bigl(\EQ\sum_s\widetilde D_s^2\Bigr)^{1/2}=o(V),
\]
since $\EQ\sum_s\widetilde D_s^2\le Cm^2/n\le CV$.

\emph{The brackets.} Let $v_{rs}=u^*(r,s)^2p_{s,r-1}(1-p_{s,r-1})$. By Corollary~\ref{cor:sums}(b) and $p_{s,r-1}\le\frac Cn$, $\sum_{s<r\le m}v_{rs}$ differs from $V$ by a variable whose mean absolute value is $o(\frac{m^2}n)=o(V)$.

\emph{The remainder.} Let $\mathsf R=\sum_s\bigl(\widetilde D_s^2-\sum_{r>s}v_{rs}\bigr)$. Since $\chi_{rs}^2-p_{s,r-1}(1-p_{s,r-1})=(1-2p_{s,r-1})\chi_{rs}$, this is the sum over $r$ of the martingale differences
\[
 \sum_{s<r}\alpha_{rs}\chi_{rs},\qquad\alpha_{rs}=2u^*(r,s)\widetilde D_s(r-1)+u^*(r,s)^2(1-2p_{s,r-1}).
\]
The $\alpha_{rs}$ depend only on the first $r-1$ rows, and $\EQ\alpha_{rs}^2\le C$. Given $\past_{r-1}$, the variance of $\h_{rs}$ is at most $\frac Cn$, and by Corollary~\ref{cor:tails}(a) the covariance of $\h_{rs}$ and $\h_{rs'}$, $s\ne s'$, is at most $n^{-2+6\delta}+Cn^{-2}$ in absolute value. Therefore
\begin{equation}\label{eq:R}
 \EQ\mathsf R^2\le C\Bigl(\frac{m^2}n+m^3n^{-2+6\delta}\Bigr),\qquad\frac{\EQ\mathsf R^2}{V^2}\le C\Bigl(\frac n{m^2}+\frac{n^{6\delta}}m\Bigr)\to0 .
\end{equation}
These three steps show that $\EQ|\Phi^*-1|\to0$.

\emph{Return to $\Phi$.} Under $\U$ the variables $\Phi$ and $\Phi^*$ have the same law, because the rows are exchangeable. So by Lemma~\ref{lem:laws} their laws under $\Q$ are at distance at most $2d_n$ in total variation. If all the $W_s$ are at most $n^{5\delta}$, then $|Y_s-\mu_s|\le n^{5\delta}+C$ and $\Phi\le Cmn^{10\delta}/V\le B$, where $B=C_3n^{17\delta}$ with a constant $C_3\ge1$. By Corollary~\ref{cor:tails}(b) this fails with probability at most $2n\exp(-n^{2\delta})$, and always $\Phi\le Cn^2$. Since $|\min(x,B)-1|$ is at most $B$ and at most $|x-1|$ for $x\ge0$,
\[
 \EQ|\Phi-1|\le\EQ|\min(\Phi,B)-1|+\EQ[\Phi;\Phi>B]\le\EQ|\Phi^*-1|+2d_nB+Cn^3\exp(-n^{2\delta}).
\]
This tends to $0$, because $d_n\le Cn^{-c_*/2}=Cn^{-50\delta}$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:clt}}
We work under $\Q$. Let
\[
 \xi_s=V^{-1/2}\bigl(Y_s-\EQ[Y_s|\past_{s-1}]\bigr),\qquad\mathsf A=\sum_{s\le m}\EQ[\xi_s^2|\past_{s-1}],
\]
so that $\Mart=\sqrt V\sum_s\xi_s$ and $\EQ\Mart^2=V\,\EQ\mathsf A$. We show that $\sum_s\EQ\xi_s^4\to0$ and that $\EQ|\mathsf A-1|\to0$. Then the proposition follows from Lemma~\ref{lem:clt}.

\emph{Fourth moments.} For $w=n^{5\delta}$ and every integer $W\in[0,m]$ we have $W^4\le W+2w^2W(W-1)+m^4\ind_{\{W>w\}}$. By Proposition~\ref{prop:formula} and Corollary~\ref{cor:tails}(a,b), $\EQ W_s\le C\frac mn$, $\EQ W_s(W_s-1)\le m^2n^{-2+6\delta}$ and $\Q(W_s>w)\le2\exp(-n^{2\delta})$. As $|Y_s|\le W_s$, we have $\EQ\xi_s^4\le16V^{-2}\,\EQ W_s^4$, and
\[
 \sum_{s\le m}\EQ\xi_s^4\le\frac C{V^2}\Bigl(\frac{m^2}n+m^3n^{-2+16\delta}+m^5\exp(-n^{2\delta})\Bigr)\le C\Bigl(\frac n{m^2}+\frac{n^{16\delta}}m+n^3\exp(-n^{2\delta})\Bigr)\to0,
\]
since $m\ge\sqrt n$ for $n$ large.

\emph{Conditional variances, $m\le n^{1-7\delta}$.} We may consider separately the orders $n$ for which $m\le n^{1-7\delta}$ and the other ones. For the first ones a direct estimate is sufficient. The conditional variance of $Y_s$ is the sum of $u(r,s)^2p_{r,s-1}(1-p_{r,s-1})$ over $r<s$, and of the covariances of the terms of $Y_s$. As in the proof of Lemma~\ref{lem:squares}, the sum over $r<s\le m$ of the first terms differs from $V$ by a variable whose mean absolute value is $o(V)$, and each covariance is at most $Cn^{-2+6\delta}$ in absolute value. So the covariances contribute at most $Cm^3n^{-2+6\delta}\le Cn^{-\delta}\frac{m^2}n=o(V)$ to $V\mathsf A$.

\emph{Conditional variances, $m>n^{1-7\delta}$.} The variables $\xi_s^2-\EQ[\xi_s^2|\past_{s-1}]$ are martingale differences, so $\EQ\bigl(\sum_s\xi_s^2-\mathsf A\bigr)^2\le\sum_s\EQ\xi_s^4\to0$. By Lemma~\ref{lem:squares} it remains to compare $\sum_s\xi_s^2$ with $\Phi$. Let $g_s'=\EQ[Y_s|\past_{s-1}]-\mu_s$. Then $\sum_s|g_s'|\le\Delta_m$, and
\[
 \EQ\bigl[|V\xi_s^2-(Y_s-\mu_s)^2|\bigm|\past_{s-1}\bigr]\le|g_s'|\,\EQ\bigl[2|Y_s-\mu_s|+|g_s'|\bigm|\past_{s-1}\bigr]\le C\frac mn|g_s'| ,
\]
because $\EQ[W_s|\past_{s-1}]$ and $|\mu_s|$ are at most $C\frac mn$. By Corollary~\ref{cor:sums}(b), $V\,\EQ|\sum_s\xi_s^2-\Phi|\le C\frac mn\EQ\Delta_m=o\bigl(\frac{m^3}{n^2}\bigr)=o(V)$.\qed

\section{All rows: the limit laws}\label{sec:allrows}

\subsection{Few blocks}\label{ss:few}
Let $m\le n$ and $\mu=\frac{\e m^2}{2n}$ be as in Theorem~\ref{thm:rows}, and suppose that $\mu\to\infty$. Fix an integer $K\ge100/\kappa$ and cut $\{1,\dots,m\}$ into $K$ intervals $J_1,\dots,J_K$ of sizes $\lfloor\frac mK\rfloor$ or $\lceil\frac mK\rceil$, called blocks. For $a\le b$ let $X[a,b]$ be the number of Hamiltonian pairs formed by a row of $J_a$ and a row of $J_b$ (two different rows of $J_a$ if $a=b$), let $N[a,b]$ be the number of the pairs of rows of this kind, and
\[
 \widehat X[a,b]=\frac1{\sqrt\mu}\Bigl(X[a,b]-\frac{\e}nN[a,b]\Bigr).
\]
Then
\begin{equation}\label{eq:sumblocks}
 X_{n,m}-\frac{\e}n\binom m2=\sqrt\mu\sum_{1\le a\le b\le K}\widehat X[a,b] .
\end{equation}
Let $\mathcal J$ be a set of at most $\frac{\kappa K}2$ blocks. Under $\U$ the joint law of the variables $\widehat X[a,b]$ with $J_a,J_b\in\mathcal J$ does not change if the rows are permuted so that the blocks of $\mathcal J$ come first. They then occupy the first $m'$ rows, with $\lfloor\frac mK\rfloor\le m'\le\tau$. For any real numbers $u_{ab}$, not all zero and at most $1$ in absolute value, Proposition~\ref{prop:clt}, with $m'$ instead of $m$, applies to $\sum u_{ab}\widehat X[a,b]$: the coefficient $u(r,s)$ is $u_{ab}$ if one of the rows is in $J_a$ and the other one in $J_b$. So this sum converges in law to a centred Gaussian variable of variance $\lim V/\mu=\sum_{a<b}u_{ab}^2\frac2{K^2}+\sum_au_{aa}^2\frac1{K^2}$. By the Cram\'er--Wold device this means that under $\U$:
\begin{equation}\label{eq:few}
\begin{minipage}{0.85\textwidth}
for every set $\mathcal J$ of at most $\kappa K/2$ blocks, the variables $\widehat X[a,b]$ with $J_a,J_b\in\mathcal J$, $a\le b$, converge jointly in law to independent centred Gaussian variables $Z_{ab}$ of variances $2/K^2$ if $a<b$ and $1/K^2$ if $a=b$.
\end{minipage}
\end{equation}
These variances do not depend on $m/n$.

\subsection{All blocks}
We now prove Theorem~\ref{thm:rows}(a). For $m=n$ it is the convergence in law in Theorem~\ref{thm:main}, since then $\mu=\frac{\e}2n$. The passage from \eqref{eq:few} to the sum over all blocks is the argument of \cite[Section~8]{Int}, which we repeat. Let $(Z_{ab})_{1\le a\le b\le K}$ be independent centred Gaussian variables with the variances of \eqref{eq:few}, for \emph{all} pairs of blocks. The variance of their sum $S_K$ is $\binom K2\frac2{K^2}+K\frac1{K^2}=1$. For $\Lambda>0$ let $\cut_\Lambda(x)=\max(-\Lambda,\min(\Lambda,x))$, and
\[
 \Xi=\sum_{a\le b}\cut_\Lambda(\widehat X[a,b]),\qquad S_{K,\Lambda}=\sum_{a\le b}\cut_\Lambda(Z_{ab}).
\]
Let $k=2\lfloor\kappa K/8\rfloor$. For $l\le k$, expand $\Xi^l$. Every product of $l$ factors involves at most $2k\le\kappa K/2$ blocks, and $\cut_\Lambda$ is bounded and continuous. So \eqref{eq:few} gives $\EU\Xi^l\to\E S_{K,\Lambda}^l$ for $l\le k$. Let $v\in\mathbb R$. For real $x$ and even $k$ we have $|\e^{\ii x}-\sum_{l<k}(\ii x)^l/l!|\le x^k/k!$. Apply this to $x=v\Xi$ and to $x=vS_{K,\Lambda}$; the sums over $l<k$ have the same limit. Hence
\[
 \limsup_{n\to\infty}\bigl|\EU\e^{\ii v\Xi}-\E\e^{\ii vS_{K,\Lambda}}\bigr|\le\frac{2v^k}{k!}\,\E S_{K,\Lambda}^k\le\frac{2v^k}{k!}\,\E S_K^k=\frac{2(v^2/2)^{k/2}}{(k/2)!} .
\]
For the second inequality expand both moments; the $Z_{ab}$ are symmetric, $\cut_\Lambda$ is odd and $|\cut_\Lambda(x)|\le|x|$, so each term of the first moment is between $0$ and the corresponding term of the second one. The probability that one of the variables $\widehat X[a,b]$ or $Z_{ab}$ is truncated has an upper limit at most $\rho(\Lambda)=2\sum_{a\le b}\PP(|Z_{ab}|\ge\Lambda)$, which tends to $0$ as $\Lambda\to\infty$. So by \eqref{eq:sumblocks}
\[
 \limsup_{n\to\infty}\Bigl|\EU\exp\Bigl(\frac{\ii v}{\sqrt\mu}\Bigl(X_{n,m}-\frac{\e}n\binom m2\Bigr)\Bigr)-\e^{-v^2/2}\Bigr|\le\frac{2(v^2/2)^{k/2}}{(k/2)!}+2\rho(\Lambda).
\]
Let $\Lambda\to\infty$ and then $K\to\infty$, so that $k\to\infty$: the left side is $0$. Since $\frac{\e}n\binom m2=\mu-\frac{\e m}{2n}$ differs from $\mu$ by a bounded number, the assertion follows from L\'evy's theorem.\qed

\subsection{Proof of Theorem~\ref{thm:rows}(b)}
Now $m$ is of the order of $\sqrt n$. By Lemma~\ref{lem:laws} we may replace $\U$ by $\Q$. Let $0<x\le1$ and $a_s=(1-x)\frac{\e(s-1)}n$. For every integer $W\ge0$ we have $0\le x^W-1+(1-x)W\le W(W-1)$. So by Corollary~\ref{cor:tails}(a), for $s\le m$,
\[
 \bigl|\EQ[x^{W_s}|\past_{s-1}]-\e^{-a_s}\bigr|\le\sum_{r<s}\Bigl|p_{r,s-1}-\frac{\e}n\Bigr|+m^2n^{-2+6\delta}+a_s^2,\qquad a_s\le\frac{3m}n .
\]
We have $x^{X_{n,m}}=\prod_{s\le m}x^{W_s}$. In the mean of this product we replace the factors $x^{W_s}$ by $\e^{-a_s}$ one after the other, from the last row to the first one, each time by conditioning on $\past_{s-1}$. All factors are in $[0,1]$. Therefore
\[
 \Bigl|\EQ x^{X_{n,m}}-\exp\Bigl(-(1-x)\frac{\e}n\binom m2\Bigr)\Bigr|\le\EQ\Delta_m+m^3n^{-2+6\delta}+\frac{9m^3}{n^2} ,
\]
and this tends to $0$ by Corollary~\ref{cor:sums}(b). So $\EQ x^{X_{n,m}}\to\e^{-(1-x)\lambda}$, which is the generating function of the Poisson law of mean $\lambda$.\qed

\subsection{Proof of Theorem~\ref{thm:degree}}
By exchangeability we may consider the first row. Let $0<x\le1$ and $\beta=(1-x)\frac{\e}n$. For a set $T$ of other rows let $D_T$ be the number of rows of $T$ which form a Hamiltonian pair with the first row. We claim that
\begin{equation}\label{eq:fewrows}
 \EU x^{D_T}=\e^{-\beta|T|}+o(1)\qquad\text{uniformly for }|T|\le\frac{\kappa n}2 .
\end{equation}
By exchangeability we may suppose that $T=\{2,\dots,|T|+1\}$, and by Lemma~\ref{lem:laws} we may replace $\U$ by $\Q$. Under $\Q$ the events $\Ham_{1s}$ are decided one after the other, and the conditional mean of $x^{\h_{1s}}$ is $1-(1-x)p_{1,s-1}$, which differs from $\e^{-\beta}$ by at most $|p_{1,s-1}-\frac{\e}n|+\beta^2$. As in the previous proof, $\EQ x^{D_T}$ differs from $\e^{-\beta|T|}$ by at most the sum of $\EQ|p_{1,s-1}-\frac{\e}n|+\beta^2$ over $s\in T$. By Propositions~\ref{prop:square} and~\ref{prop:formula} and Lemma~\ref{lem:laws}, $\EQ|p_{1,s-1}-\frac{\e}n|\le(\eta_nn^{-3})^{1/2}+C\frac{d_n}n=o(\frac1n)$, uniformly in $s$. This proves \eqref{eq:fewrows}.

Let $L\ge1$ be an integer and $K=\lceil4L/\kappa\rceil$. Cut the $n-1$ other rows into $K$ blocks $T_1,\dots,T_K$, of sizes $\lfloor\frac{n-1}K\rfloor$ or $\lceil\frac{n-1}K\rceil$, and let
\[
 y_a=1-x^{D_{T_a}},\qquad z_a=1-\e^{-\beta|T_a|}\qquad(a\le K).
\]
These numbers are in $[0,1]$. Let $S_l$ be the elementary symmetric polynomial of degree $l$ in $K$ variables. By Bonferroni's inequalities for independent events of probabilities $v_1,\dots,v_K\in[0,1]$,
\[
 \Bigl|\prod_{a\le K}(1-v_a)-\sum_{l<L}(-1)^lS_l(v_1,\dots,v_K)\Bigr|\le S_L(v_1,\dots,v_K).
\]
We use this for the numbers $y_a$ and for the numbers $z_a$. We have $\prod_a(1-y_a)=x^D$, where $D$ is the number of rows which form a Hamiltonian pair with the first row, and $\prod_a(1-z_a)=\e^{-\beta(n-1)}$. For $l\le L$, expand the products in $S_l(y)$: it is a linear combination of variables $x^{D_T}$, where $T$ is a union of at most $L$ blocks, so that $|T|\le\frac{\kappa n}2$. The numbers of terms and the coefficients depend only on $K$ and $l$, and $S_l(z)$ is the same linear combination of the numbers $\e^{-\beta|T|}$. By \eqref{eq:fewrows}, $\EU S_l(y)=S_l(z)+o(1)$. For $n$ large, $z_a\le\beta|T_a|\le\frac3K$. Hence
\[
 \limsup_{n\to\infty}\bigl|\EU x^D-\e^{-\beta(n-1)}\bigr|\le2\limsup_{n\to\infty}S_L(z)\le2\binom KL\Bigl(\frac3K\Bigr)^L\le\frac{2\cdot3^L}{L!} .
\]
This is true for every $L$. So $\EU x^D\to\e^{-(1-x)\e}$ for $0<x\le1$, and this is the generating function of the Poisson law of mean $\e$.\qed

\section{All rows: the mean and the variance}\label{sec:variance}

Convergence in law says nothing about the moments of $X_n$, which could come from rare squares with many more Hamiltonian pairs than usual. We now exclude this.

\begin{proposition}\label{prop:tail}
Let $m\le\tau$, let $u(r,s)\in[-1,1]$ be any deterministic coefficients, and let $\Mart$ be as in \eqref{eq:decomposition}; neither \eqref{eq:V} nor $m^2/n\to\infty$ is needed here. For $n$ large and all $v\ge0$,
\[
 \Q(|\Mart|\ge v)\le2\exp\bigl(-c\min(v^2n^{-1-8\delta},\,vn^{-4\delta})\bigr).
\]
\end{proposition}
\begin{proof}
Let $\theta=n^{-4\delta}$ and $\eta_s=Y_s-\EQ[Y_s|\past_{s-1}]$. Then $|\eta_s|\le W_s+C$. Since $\e^x\le1+x+x^2\e^{|x|}$ and $x^2\le2\e^{|x|}$, Corollary~\ref{cor:tails}(c) gives for $|\lambda|\le\theta$
\[
 \EQ[\e^{\lambda\eta_s}|\past_{s-1}]\le1+\lambda^2\,\EQ[\eta_s^2\e^{\theta|\eta_s|}|\past_{s-1}]\le1+\frac{2\lambda^2}{\theta^2}\,\EQ[\e^{2\theta|\eta_s|}|\past_{s-1}]\le\exp(C\lambda^2n^{8\delta}).
\]
So $\EQ\e^{\lambda\Mart}\le\exp(C_2\lambda^2n^{1+8\delta})$ for $|\lambda|\le\theta$. By Markov's inequality, with $\lambda=\pm\min(\frac v{2C_2n^{1+8\delta}},\theta)$, the probability that $\pm\Mart\ge v$ is at most $\exp(-|\lambda|v+C_2\lambda^2n^{1+8\delta})\le\exp(-\frac12|\lambda|v)$.
\end{proof}

\begin{proposition}\label{prop:UI}
Let $m\ge c_2n$, $m\le\tau$, and suppose that \eqref{eq:V} holds, where $c_1$ and $c_2$ are fixed. Then
\[
 \lim_{L\to\infty}\limsup_{n\to\infty}\EU\Bigl[\frac{\Mart^2}n;\,|\Mart|>L\sqrt n\Bigr]=0\qquad\text{and}\qquad\EU\frac{\Comp^2}n\to0 .
\]
\end{proposition}
\begin{proof}
The second assertion follows from $|\Comp|\le\Delta_m$ and Corollary~\ref{cor:sums}(a). For the first one, we distinguish two cases, as in \cite[Section~9]{Int}.

\emph{Values at most $n^{1+5\delta}$.} Let $f=\frac{\Mart^2}n\ind_{\{L\sqrt n<|\Mart|\le n^{1+5\delta}\}}$ and $\lambda=n^{-50\delta}$. In \eqref{eq:DV} we have $\Ent_n/\lambda\le Cn^{-100\delta+50\delta}\to0$, and $\log\EQ\e^{\lambda f}\le\EQ[\e^{\lambda f}-1]$. Where $\lambda f\le1$ we use $\e^{\lambda f}-1\le2\lambda f$. So
\[
 \EU f\le o(1)+2\,\EQ\Bigl[\frac{\Mart^2}n;|\Mart|>L\sqrt n\Bigr]+\frac1\lambda\,\EQ\bigl[\e^{\lambda f};\lambda f>1\bigr].
\]
By Proposition~\ref{prop:clt}, under $\Q$ the variables $\Mart/\sqrt V$ converge in law and their second moments converge to the second moment of the limit. So their squares are uniformly integrable. As $V\le Cn$, the same is true for the variables $\Mart^2/n$, and the upper limit of the second term tends to $0$ as $L\to\infty$. In the last term let $v=\lfloor|\Mart|\rfloor$. We have $\frac12n^{\frac12+25\delta}\le v\le n^{1+5\delta}$ and $\lambda f\le\lambda\frac{(v+1)^2}n\le2v^2n^{-1-50\delta}$. This is much smaller than $v^2n^{-1-8\delta}$, and it is at most $2vn^{-45\delta}$, which is much smaller than $vn^{-4\delta}$. So by Proposition~\ref{prop:tail} the contribution of each integer $v$ to $\EQ[\e^{\lambda f};\lambda f>1]$ is at most
\[
 2\exp\Bigl(-\frac c2\min(v^2n^{-1-8\delta},vn^{-4\delta})\Bigr)\le2\exp(-n^{\delta}),
\]
and the last term tends to $0$.

\emph{Larger values.} Always $|\Mart|\le Cn^2$. For $v>n^{1+5\delta}$ the exponent in Proposition~\ref{prop:tail} is at most $-cn^{1+\delta}$, because $v^2n^{-1-8\delta}\ge n^{1+2\delta}$ and $vn^{-4\delta}\ge n^{1+\delta}$. By the last assertion of Lemma~\ref{lem:laws},
\[
 \EU\Bigl[\frac{\Mart^2}n;|\Mart|>n^{1+5\delta}\Bigr]\le Cn^3\,\e^{Cn\log^2n}\cdot2\e^{-cn^{1+\delta}}\to0 .\qedhere
\]
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:main}]
Let $m=n$ and $K=\lceil100/\kappa\rceil$ in Section~\ref{ss:few}, so that $\mu=\frac{\e}2n$. For blocks $J_a$, $J_b$ with $a\le b$ we may suppose, by exchangeability, that they come first. They occupy at most $2\lceil\frac nK\rceil\le\tau$ rows, and $\sqrt\mu\,\widehat X[a,b]=\Mart+\Comp$, where the coefficient $u(r,s)$ is $1$ for the pairs counted by $N[a,b]$ and $0$ otherwise. By Proposition~\ref{prop:UI}, applied with the number of these rows instead of $m$, the squares of the variables $\widehat X[a,b]$ are uniformly integrable under $\U$. By \eqref{eq:sumblocks}, $(X_n-\frac{\e(n-1)}2)/\sqrt\mu$ is a sum of a bounded number of such variables, so its square is also uniformly integrable. It converges in law to $\mathcal N(0,1)$. So its mean tends to $0$ and its second moment to $1$. These are the first two assertions of Theorem~\ref{thm:main}, since replacing $n-1$ by $n$ changes the centre by a constant.
\end{proof}

\section{Numerical data and remarks}\label{sec:remarks}

\subsection{Data for all rows}
Gill, Mammoliti and Wanless \cite[Table~1]{GMW} give the mean and the standard deviation of $X_n$ in samples of one million Latin squares. If the events $\Ham_{rs}$ were uncorrelated, with probability $\e/n$, the quotient of the variance by the mean would be $1-\frac{\e}n$. The following table compares the quotient which we compute from their data, rounded as in their table, with this number.
\begin{center}
\small
\begin{tabular}{@{}lccccccccc@{}}
\toprule
$n$&10&15&20&25&30&35&40&45&50\\
\midrule
mean \cite{GMW}&12.2&19.0&25.8&32.6&39.4&46.2&53.0&59.8&66.6\\
standard deviation \cite{GMW}&3.05&3.98&4.74&5.40&5.99&6.54&7.03&7.50&7.94\\
variance$/$mean&0.76&0.83&0.87&0.89&0.91&0.93&0.93&0.94&0.95\\
$1-\e/n$&0.73&0.82&0.86&0.89&0.91&0.92&0.93&0.94&0.95\\
\bottomrule
\end{tabular}
\end{center}
By exhaustive enumeration the exact values of the mean and of the variance are $3$ and $3$ for $n=4$, $\frac{45}7$ and $\frac{75}{49}$ for $n=5$, and $\frac{45}7$ and $\frac{555}{98}$ for $n=6$.

\subsection{The first half of the rows}
We have simulated the row by row construction, for the first $\frac n2$ rows; each row is obtained by random transpositions from a random permutation, so it is only approximately uniform. For $n=60$, $120$, $240$, $400$ the mean number of Hamiltonian pairs was $19.709(12)$, $40.07(4)$, $80.95(13)$, $134.98(31)$, where the number in parentheses is the standard error in units of the last digit; the numbers $\frac{\e}n\binom{n/2}2$ are $19.708$, $40.095$, $80.869$, $135.235$. The quotients of the variance by the mean were $0.958(4)$, $0.975(9)$, $1.00(2)$, $1.02(4)$. \programsplace

\subsection{Parities}\label{ss:parity}
A permutation which is a single cycle of length $n$ has the sign $(-1)^{n-1}$. So two rows $r,s$ can form a Hamiltonian pair only if their signs satisfy $\eps_r\eps_s=(-1)^{n-1}$. In particular, for $n$ even three rows never form three Hamiltonian pairs, as observed in \cite[Section~7]{GMW}, and for three rows $r,r',s$ the events $\Ham_{rs}$ and $\Ham_{r's}$ are strongly dependent, given the signs of $r$ and $r'$. One expects that, given the signs of $r$ and $r'$ only, the joint probability of these two events is close to $2(\frac{\e}n)^2$ if $\eps_r=\eps_{r'}$, and it is $0$ otherwise. On average this is $(\frac{\e}n)^2$, in accordance with the joint probability announced by Le \cite{Le}, and Theorem~\ref{thm:main} shows that the effect on the variance is not visible to leading order. Heuristically it has the order of a constant: if the signs were independent and the pairs with compatible signs were Hamiltonian with probability $\frac{2\e}n$, the mean of $X_n$ given the signs would be $\frac{\e(n-1)}2\pm\frac{\e}2(\frac{S^2}n-1)$ with $S=\sum_r\eps_r$, where the sign is $+$ for $n$ odd and $-$ for $n$ even, and the covariance of $X_n$ and $S^2/n$ would be $\pm\e(1-\frac1n)$, that is $-2.58$ for $n=20$ and $2.59$ for $n=21$. In simulations with the Markov chain of Jacobson and Matthews \cite{JM} we found $-2.56$ and $2.65$, with about $5\cdot10^4$ squares for each order. We have also run this chain for $n=40$, $41$, $60$, with $6014$, $5562$ and $1467$ squares; the covariances were $-2.56$, $2.38$, $-2.70$, and the quotients of the variance by the mean $0.89$, $0.90$, $0.94$. The squares given by successive steps are correlated, so we give no standard errors, and for the variance the much larger samples of \cite{GMW} are more reliable, for the orders which they treat.

\subsection{Other cycle types}
Let $\mathcal C_n$ be a set of cycle types of permutations of $n$ objects without fixed points, and count the pairs of rows whose permutation has its cycle type in $\mathcal C_n$. If $p_n$ is the probability of $\mathcal C_n$ for a uniformly random permutation without fixed points, one expects a Gaussian limit if $p_n\to0$ and $n^2p_n\to\infty$, and a Poisson limit if $n^2p_n$ converges to a positive number. We have not proved this. If $np_n$ stays between two positive constants, the proof of the limit law for all rows in Sections~\ref{sec:firstrows} and~\ref{sec:allrows} uses only three facts which depend on the cycle type: a bound $\frac Cn$ for the conditional probability of one event, for every history; the bounds of Corollary~\ref{cor:tails} for several events which share the new row; and the fact that the conditional probabilities are $p_n(1+o(n^{-1/2}))$ on average, in the sense of Corollary~\ref{cor:sums}. For other orders of $p_n$ the estimates would have to be adapted as well. The identity \eqref{eq:identity}, which gives the first and the third fact here, is special for a single cycle.

\subsection{What is not proved}
We have no rate of convergence in the three theorems, and no estimate of the error terms $o(\sqrt n)$ and $o(1)$ in Theorem~\ref{thm:main}. We have not studied the joint law of the numbers of Hamiltonian pairs of rows, of columns and of symbols. The analogous questions for one-factorizations of complete graphs, on pairs of factors whose union is a Hamiltonian cycle, are not treated here.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. In unpublished notes on random permutations with given weights, Astra~6.3 had found the formula which expresses the probability of a single cycle by a determinant with a relative error $O(\frac1n)$, for doubly stochastic matrices with a spectral gap, together with the derivation of the identity \eqref{eq:identity} from characteristic polynomials. Both are used in Section~\ref{sec:pair}, where the proof is a different one in a special case, except for this derivation and for the use of Hadamard's inequality. As said in Section~\ref{ss:credit}, the identity is due to Liu, and a similar formula is due to Divoux and Wang. Everything else was found with Claude Opus~5.6 (Anthropic), used through Claude Code: the statements of the theorems, the other proofs, including their main ideas except for what is credited to others in Section~\ref{ss:credit}, the text, the programs and the bibliography. The formal proof in Lean was written and audited by separate AI agents (Claude Opus~5.6 and Claude Sonnet~5.6). When it was finished, several proofs in Sections~\ref{sec:pair} to~\ref{sec:allrows} were shortened, partly by following it. The author directed the work. The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper or the formal statements.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}